%% file: c146_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{xurl}
\hypersetup{pdftitle={Strict jump-support thresholds for fermionic Gibbs stationarity},pdfauthor={Mark Gladden},pdfsubject={C146 / CXS61-10a}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{I}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\wvec}{\boldsymbol\gamma}
\newcommand{\rhost}{\rho_\beta}
\newcommand{\Rst}{R_*}
\newcommand{\adj}{\dagger}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Strict jump-support thresholds for fermionic Gibbs stationarity}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
How much strict jump support is needed for nonzero Markovian noise to leave a fermionic Gibbs state stationary? For a gapped, dispersive equal-hopping/pairing ring of $N\geq4$ sites, we minimize the largest cyclic interval supporting a jump, allowing arbitrary nonlinear jumps and an unrestricted coherent correction on the full Fock space. At every finite positive inverse temperature, the minimum lies between $\lfloor N/4\rfloor+1$ and $\lfloor N/2\rfloor+1$. The lower value is attained at sufficiently high temperature. At sufficiently low temperature, the minimum is $(N+1)/2$ for odd $N\geq5$, while even $N$ retains the one-site bracket $N/2\leq\Rst\leq N/2+1$. All temperature regimes are at fixed size and couplings. The high-temperature proof combines a positive, same-patch realization of quadratic derivatives with finite-grid interpolation. The low-temperature obstruction uses a strict ground-population flux inequality and faithful ground-state reductions on fewer than half the sites. A complementary real-kernel construction places a thermal-reversal jump on any patch larger than half the system, using the established KMS coherent correction. Exact rational certificates resolve several finite instances, including minimum support four for $N=6$, couplings $(3,4)$, and every finite $\beta\geq24$. These results concern stationary noise, not uniqueness, mixing, or efficient preparation.
\end{abstract}
\vspace{0.7em}]

\input{sections/01_introduction}
\input{sections/02_model_results}
\input{sections/03_upper}
\input{sections/04_lower}
\input{sections/05_high_temperature}
\input{sections/06_discussion_verification}
\clearpage
\onecolumn
\appendix
\renewcommand{\theequation}{\Alph{section}\arabic{equation}}
\renewcommand{\theHequation}{\Alph{section}.\arabic{equation}}
\input{sections/appendices}

\bibliographystyle{unsrtnat}
\bibliography{references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}

%% file: sections/01_introduction.tex
\section{Introduction}\label{sec:introduction}
A local dissipative event can change the populations of a Gibbs state in ways that no Hamiltonian can undo. This makes exact stationarity a nontrivial locality problem even when no convergence to the target is required. We ask for the smallest possible support of a nonscalar jump in any generator that leaves a specified finite-volume Gibbs state stationary. The coherent correction is free: the resource is \emph{jump support}, not locality of the entire generator.

For one paired quadratic fermion family, we obtain two different support scales. The exact high-temperature minimum is approximately one quarter of the ring. At low temperature the answer is approximately one half, with an exact odd-size law and a one-site bracket at even size. For example, the six-site ring with couplings $(3,4)$ admits two-site jumps at sufficiently high temperature, whereas every finite $\beta\geq24$ requires four sites. The intermediate-temperature values and any monotonicity remain open.

Three ingredients explain these scales. First, at a faithful even Gaussian state, arbitrary local nonlinear jumps have a \emph{positive, same-patch linear realization of their quadratic derivatives}. This yields an equivalence of stationary-existence problems, not an equivalence of dynamics. Finite Fourier sampling then turns the high-temperature problem into a polynomial degree constraint. Second, a faithful local ground-state reduction makes every nonscalar jump on that patch deplete the ground-state population at sufficiently low temperature. Third, a rectangular real-kernel condition produces a compact thermal-reversal jump whenever the patch contains more than half the modes.

The last construction uses established KMS structure, not a new detailed-balance formula. Fagnola and Umanit\`a characterize KMS-symmetric generators~\cite{FagnolaUmanita}; Ding, Li, and Lin give an explicit thermal-reversal parametrization and coherent correction~\cite{DingLiLin}. Spectral stabilizability identifies the dissipative components that coherent control cannot cancel~\cite{Linowski}. Our question is whether operators satisfying these requirements can have \emph{exactly} bounded support on a prescribed finite ring.

The Gaussian analysis builds on Bravyi's covariance description~\cite{Bravyi}, the variational Gaussian projection of Kraus and Osborne~\cite{KrausOsborne}, and quasi-free Lindblad dynamics as organized by Barthel and Zhang~\cite{BarthelZhang}. The extra information needed here is positivity, support preservation, and nontriviality of the state-specific realization. Related rational-covariance restrictions for translation-invariant quasi-free systems appear in Zhang and Barthel~\cite{ZhangBarthelCriticality}; our finite-grid obstruction does not divide by a damping matrix.

The low-temperature argument belongs near the literature on reduced-state constraints and local cooling. Ticozzi and Viola use local reduced supports in dissipative pure-state stabilization~\cite{TicozziViola}; \v{Z}nidari\v{c} derives local-cooling limitations~\cite{Znidaric}; Zhang and Barthel discuss pure-state stationarity and finite-support Fermi-sea obstructions~\cite{ZhangBarthelIrreducibility}. Strong local passivity likewise relates full-rank ground-state reductions to low-temperature restrictions on local operations~\cite{FreyFunoHotta,AlhambraEtAl}. Here the quantity controlled is a strict \emph{ground-population derivative} for each nonscalar jump. The ring-specific polynomial argument and a matching compact construction turn that inequality into support laws.

Exact support is also distinct from rapidly decaying tails. The Gibbs samplers of Chen, Kastoryano, and Gily\'en~\cite{ChenKastoryanoGilyen}, Ding, Li, and Lin~\cite{DingLiLin}, and \v{S}m\'{i}d and collaborators~\cite{Smid} address preparation and mixing questions not settled by the stationary constructions here. Section~\ref{sec:discussion} compares other locality conventions. After the model and proof map in Section~\ref{sec:model}, Sections~\ref{sec:upper}--\ref{sec:high} prove the support laws; Appendices~\ref{app:reduction}--\ref{app:cert} supply the analytic and certificate details.

%% file: sections/02_model_results.tex
\section{Model and support resource}\label{sec:model}
Set $\hbar=k_{\mathrm B}=1$, so that $\beta$ has units of inverse energy. Let $c_j$ be CAR annihilators on a periodic ring, $j\in\mathbb Z/N\mathbb Z$, and put
\begin{equation}
 a_j=c_j+c_j^\adj,\qquad b_j=-\ii(c_j-c_j^\adj).
\end{equation}
We order the $2N$ Majoranas as $\wvec=(a_0,b_0,\ldots,a_{N-1},b_{N-1})^T$, with $\{\gamma_r,\gamma_s\}=2\delta_{rs}$. On the \emph{full} $2^N$-dimensional Fock space, consider
\begin{equation}\label{eq:hamiltonian}
 K_0=-\frac{\ii}{2}\sum_j(v a_jb_j+w a_jb_{j+1})
     =\frac{\ii}{4}\wvec^T A\wvec,
\end{equation}
where $A$ is real antisymmetric. Throughout,
\begin{equation}\label{eq:assumptions}
 N\geq4,\qquad v,w\in\mathbb R\setminus\{0\},\qquad |v|\ne|w|.
\end{equation}
This is the equal-magnitude hopping/pairing subfamily, not a general anisotropic paired chain. For a translation-invariant matrix with site blocks, use $O(k)=\sum_d O_{0d}e^{\ii kd}$. Then
\begin{align}
 h(k)&=\ii A(k)=w\sin k\,\sigma_x+(v+w\cos k)\sigma_y,\label{eq:symbol}\\
 E(k)&=\sqrt{v^2+w^2+2vw\cos k},\qquad k=2\pi j/N.\label{eq:energy}
\end{align}
The many-body ground state $\Omega$ is unique, and the excitation gap is
\begin{equation}\label{eq:gap}
 \Delta_N=\min_k E(k)\geq\bigl||v|-|w|\bigr|>0.
\end{equation}
Its density operator is even and Gaussian; its vector need not have even parity. The target
\begin{equation}
 \rhost=Z^{-1}e^{-\beta K_0},\qquad 0<\beta<\infty,
\end{equation}
is faithful and is not projected onto a parity or particle-number sector.

A jump supported on $S$ belongs to the unital CAR algebra generated by $c_j,c_j^\adj$, $j\in S$. Thus ``$R$ sites'' means a cyclic interval containing at most $R$ physical fermionic sites, not the length of a Jordan--Wigner spin string. Write
\begin{align}\label{eq:generator}
 \cL(\rho)&=-\ii[K_0+H_c,\rho]+\sum_\alpha\cD_{L_\alpha}(\rho),\nonumber\\
 \cD_L(\rho)&=L\rho L^\adj-\tfrac12\{L^\adj L,\rho\}.
\end{align}
Define $\Rst(N,\beta;v,w)$ as the least $R$ for which a finite jump family, with at least one nonscalar member and every member supported on such an interval, satisfies $\cL(\rhost)=0$ for some Hermitian $H_c$. The optimization is over such families and their representations, not over the displayed jumps of a fixed dissipator.

Jumps may have arbitrary nonlinear degree, mixed parity, identity offsets, and overlapping or inhomogeneous supports. The correction $H_c$ is unrestricted in support and degree: $K_0$ specifies the target, not a prescribed total coherent generator. Our upper bounds use linear jumps and quadratic corrections, but the corrections are generally global. We impose no detailed-balance, uniqueness, irreducibility, or convergence condition. Nontriviality excludes a purely Hamiltonian evolution disguised by scalar jumps. At $\beta=0$, the same optimization gives $\Rst=1$: an onsite Hermitian jump preserves the maximally mixed state. The positive-temperature lower bound is therefore discontinuous at this endpoint. No lower bound on noise strength is imposed.

An odd linear jump is allowed: its dissipator preserves even density operators although the jump itself changes parity. Allowing mixed-parity jumps enlarges the class excluded by the lower bounds; the constructions need only homogeneous odd jumps and even quadratic Hamiltonians. Strict CAR support is the convention throughout, without a claim about a microscopic reservoir implementation.

\begin{table*}[t]
\caption{Proof map. Temperature regimes in Theorem~\ref{thm:main} are at fixed $N,v,w$. None of these steps assumes uniqueness or mixing.}\label{tab:main}
\centering\small\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{}p{1.35in}p{2.45in}X@{}}\toprule
Ingredient & Mechanism & Role in the support law\\\midrule
Positive same-patch realization (Proposition~\ref{prop:realization}) & Preserve quadratic derivatives, positive noise, and each patch & Allows the high-temperature argument to cover arbitrary nonlinear jumps\\
Finite-grid argument (Section~\ref{sec:high}) & Degree $R-1$ noise symbols; signed-energy zero count; positive interpolation & Universal quarter-ring lower bound and high-temperature attainment\\
Ground-population flux (Proposition~\ref{prop:flux}, Lemma~\ref{lem:faithful}) & Faithful reductions below half the ring; all nonscalar fluxes strictly negative & Low-temperature lower bound, without Gaussianizing the jumps\\
Compact thermal reversal (Proposition~\ref{prop:upper}) & More local real unknowns than exterior constraints & All-temperature upper bound on any patch larger than half the modes\\\bottomrule
\end{tabularx}
\end{table*}

\subsection{Support laws}\label{sec:results}
\begin{theorem}[High- and low-temperature support]\label{thm:main}
Under~\eqref{eq:assumptions}, the following hold.
\begin{enumerate}
\item For every finite $\beta>0$,
\begin{equation}\label{eq:allbounds}
 \lfloor N/4\rfloor+1\leq\Rst\leq\lfloor N/2\rfloor+1.
\end{equation}
\item For every fixed $N,v,w$, there is $\beta_{\rm hi}>0$ such that
\begin{equation}\label{eq:highlaw}
 \Rst=\lfloor N/4\rfloor+1\qquad(0<\beta<\beta_{\rm hi}).
\end{equation}
\item For every fixed odd $N\geq5$ and $v,w$, there is $\beta_{\rm lo}<\infty$ such that
\begin{equation}\label{eq:oddlow}
 \Rst=(N+1)/2\qquad(\beta>\beta_{\rm lo}).
\end{equation}
For even $N$, at sufficiently large $\beta$,
\begin{equation}\label{eq:evenlow}
 N/2\leq\Rst\leq N/2+1.
\end{equation}
\end{enumerate}
The temperature thresholds may depend on the size and couplings; no common thermodynamic-limit threshold is asserted.
\end{theorem}

The two bounds in~\eqref{eq:evenlow} are not identified in general. There is, however, an explicit even-size equality:
\begin{corollary}[Six-site certificate]\label{cor:six}
For $N=6$, $v=3$, $w=4$, and every finite $\beta\geq24$,
\begin{equation}
 \Rst(6,\beta;3,4)=4.
\end{equation}
\end{corollary}

\subsection{Why coherent compensation does not trivialize the problem}\label{sec:proofmap}
For orientation, write $\rho=\sum_\lambda\lambda P_\lambda$ and $D_\rho=\sum_\alpha\cD_{L_\alpha}(\rho)$. The spectral stabilizability criterion~\cite{Linowski} is
\begin{equation}\label{eq:blockcriterion}
 \begin{gathered}
 \exists H_c=H_c^\adj:\ -\ii[H_c,\rho]+D_\rho=0\\
 \Longleftrightarrow\quad P_\lambda D_\rho P_\lambda=0
 \quad\text{for every }\lambda.
 \end{gathered}
\end{equation}
Indeed, a commutator has zero blocks within each eigenspace of $\rho$; all off-block entries can be solved for by dividing by the nonzero eigenvalue differences. In a degenerate spectrum the \emph{whole} diagonal blocks must vanish, not just selected diagonal entries.

The low-temperature proof violates one necessary diagonal condition with the same strict sign for every jump. The high-temperature proof first uses necessary two-point conditions, then constructs a Gaussian evolution for which those conditions imply full-state stationarity. The upper construction checks the full density-matrix equation directly. Table~\ref{tab:main} gives the dependencies.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/support_laws.pdf}
\caption{Pointwise support laws from Theorem~\ref{thm:main}. High- and low-temperature statements each hold in a regime depending on the fixed size and couplings; these points do not describe one common inverse temperature across sizes. The even-size vertical segments join the two possible integer values; they are bounds, not statistical error bars. No intermediate-temperature curve is asserted.}
\label{fig:supportlaws}
\end{figure}

%% file: sections/03_upper.tex
\section{A compact thermal-reversal construction}\label{sec:upper}
We first prove the upper bound because it applies to every faithful even Gaussian state, independently of the special ring symbol.

\begin{proposition}[More than half the modes suffice]\label{prop:upper}
Let $\rho=Z^{-1}e^{-\beta K_0}$ be a faithful even Gaussian state on $N$ modes, with $K_0=(\ii/4)\wvec^T A\wvec$ and $A$ real antisymmetric. On any set of $R>N/2$ modes, there is a nonzero linear jump $L$ and a quadratic Hermitian $H_c$ such that
\begin{equation}\label{eq:upperstationary}
 -\ii[H_c,\rho]+\cD_L(\rho)=0.
\end{equation}
No locality assertion is made for $H_c$.
\end{proposition}

\begin{proof}
Let $P$ be the $2R$ Majorana coordinates in the chosen patch and $B$ its complement. Define the real antisymmetric matrix
\begin{equation}\label{eq:Tbeta}
 T_\beta=\tan(\beta A/4)=-\ii\tanh(\ii\beta A/4).
\end{equation}
Its singular values are strictly below one. The real matrix $(T_\beta)_{B,P}$ has $2R$ columns and $2N-2R$ rows. Therefore there is $u\ne0$ such that
\begin{equation}\label{eq:local_kernel}
 u_B=0,\qquad (T_\beta)_{B,P}u_P=0,
\end{equation}
and its kernel has dimension at least $4R-2N$. Set
\begin{equation}\label{eq:ell}
 \ell=(\Id-\ii T_\beta)u,\qquad L=\ell^T\wvec.
\end{equation}
Both the real and imaginary parts of $\ell$ vanish outside $P$. Its real part is $u$, so $L\ne0$.

The coefficient equation for thermal reversal is
\begin{equation}\label{eq:thermal}
 L\rho^{1/2}=\rho^{1/2}L^\adj
 \quad\Longleftrightarrow\quad
 \ell=e^{-\ii\beta A/2}\overline\ell.
\end{equation}
Indeed, $[K_0,\wvec]=-\ii A\wvec$. Since $\cos(\beta A/4)$ is invertible, write $u=\cos(\beta A/4)x$ for real $x$. Equation~\eqref{eq:ell} then becomes $\ell=e^{-\ii\beta A/4}x$, which satisfies~\eqref{eq:thermal}.

For completeness, the coherent correction can be checked directly. Put $Q=L^\adj L$, and use an energy eigenbasis $K_0|m\rangle=\mathcal E_m|m\rangle$. Define
\begin{equation}\label{eq:Hc}
 (H_c)_{mn}=\frac{\ii}{2}
 \tanh\!\left(\frac{\beta(\mathcal E_m-\mathcal E_n)}4\right)Q_{mn}.
\end{equation}
It is Hermitian and vanishes within equal-energy blocks. If $p_m=Z^{-1}e^{-\beta\mathcal E_m}$, thermal reversal gives
\begin{equation}\label{eq:Dentry}
 (\cD_L\rho)_{mn}
 =\left(\sqrt{p_mp_n}-\frac{p_m+p_n}{2}\right)Q_{mn}.
\end{equation}
The contribution $-\ii(H_c)_{mn}(p_n-p_m)$ is the negative of~\eqref{eq:Dentry}; this also holds when the energies coincide. Thus~\eqref{eq:upperstationary} holds on the full density matrix. Finally, $Q$ is scalar plus quadratic, and this finite-dimensional operator space is preserved by the spectral function of $\operatorname{ad}_{K_0}$ in~\eqref{eq:Hc}. Its scalar part is annihilated, so $H_c$ is quadratic.
\end{proof}

Thermal reversal and~\eqref{eq:Hc} are established KMS machinery: see Fagnola--Umanit\`a~\cite[Theorem~18]{FagnolaUmanita} and Ding--Li--Lin~\cite[Theorem~10 and Section~3.1]{DingLiLin}. The support conclusion here comes from the real local-kernel condition~\eqref{eq:local_kernel}. The auxiliary generator in~\eqref{eq:upperstationary} can be chosen KMS symmetric. Adding the commuting physical Hamiltonian $K_0$ preserves stationarity, but does not generally preserve literal KMS self-adjointness of the whole Heisenberg generator. The companion supplement uses literal whole-generator KMS symmetry in a separate number-conserving problem.

Choosing a consecutive patch of size $\lfloor N/2\rfloor+1$ proves the upper half of~\eqref{eq:allbounds}. The construction provides one nonscalar jump. It makes no claim that this one-jump generator is irreducible or relaxing.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/thermal_reversal_patch.pdf}
\caption{Support mechanism of Proposition~\ref{prop:upper}, illustrated by five consecutive sites of a nine-mode ring. The rectangular cross-patch matrix has a nontrivial real kernel when $R>N/2$, permitting a supported thermal-reversal jump. The coherent correction is unrestricted and is generally global. This is a construction schematic, not a dynamical simulation or a mixing claim.}
\label{fig:thermalpatch}
\end{figure}

%% file: sections/04_lower.tex
\section{Low-temperature support obstruction}\label{sec:lower}
The lower bound does not use a Gaussian reduction of the jump. It follows from a single diagonal entry of the full stationarity equation.

\subsection{A ground-population flux inequality}
\begin{proposition}[Faithful local ground state]\label{prop:flux}
Let $K_0$ have a unique ground state $\Omega$, gap $\Delta>0$, and Gibbs state $\rho_\beta$. Suppose the reduction of $|\Omega\rangle\langle\Omega|$ to a patch $S$ has smallest and largest eigenvalues $m_S>0$ and $M_S$. If
\begin{equation}\label{eq:fluxcondition}
 e^{-\beta\Delta}M_S<m_S,
\end{equation}
then every nonscalar jump supported on $S$ makes a strictly negative contribution to the derivative of the ground-state population. Any family of jumps satisfying this condition on their respective patches is incompatible with stationarity, regardless of the coherent Hamiltonian.
\end{proposition}
\begin{proof}
For one jump put $c=\langle\Omega|L|\Omega\rangle$ and $B=L-c\Id$. This subtraction is only an algebraic device in the following population calculation; we are not changing the GKSL representation or absorbing an identity offset into a prescribed Hamiltonian. In an energy eigenbasis, with $p_0$ the Gibbs ground-state weight,
\begin{align}\label{eq:fluxsum}
 \langle\Omega|\cD_L(\rho_\beta)|\Omega\rangle
 &=\sum_{n\ne0}p_n|\langle\Omega|B|n\rangle|^2\nonumber\\
 &\quad-p_0\sum_{n\ne0}|\langle n|B|\Omega\rangle|^2.
\end{align}
Since $p_n\leq p_0e^{-\beta\Delta}$ and $\langle\Omega|B|\Omega\rangle=0$, this is at most
\begin{align}
 &p_0\left(e^{-\beta\Delta}\langle BB^\adj\rangle_\Omega
                   -\langle B^\adj B\rangle_\Omega\right)\nonumber\\
 &\qquad\leq -p_0(m_S-e^{-\beta\Delta}M_S)\Tr_S(B^\adj B).
 \label{eq:fluxbound}
\end{align}
The reduction and trace are those of the full CAR patch algebra, identified with the $2^{|S|}$-dimensional matrix algebra; no parity-sector trace is taken. It is positive for a nonscalar $L$. The diagonal matrix element of any commutator with $\rho_\beta$ is zero in the same basis. Thus neither a Hamiltonian nor other strictly negative jump contributions can cancel~\eqref{eq:fluxbound}.
\end{proof}

This is a finite-temperature use of a local full-rank condition. Its strict jump-by-jump population statement is the ingredient needed here; related local-passivity results concern energy changes under local channels~\cite{FreyFunoHotta,AlhambraEtAl}. It is compatible with, but different from, the pure-state common-eigenvector criterion in Refs.~\cite{Znidaric,ZhangBarthelIrreducibility}. It also gives an explicit sufficient inverse-temperature threshold,
\begin{equation}\label{eq:betacrit}
 \beta>\Delta^{-1}\log(M_S/m_S).
\end{equation}
This threshold need not be optimal.

\subsection{Ground-state faithfulness below half the ring}
\begin{lemma}[Strict sub-half faithfulness]\label{lem:faithful}
For~\eqref{eq:hamiltonian}--\eqref{eq:assumptions}, the ground-state reduction on every consecutive interval of $R$ sites is faithful whenever $2R<N$.
\end{lemma}
\begin{proof}
The canonical form of a reduced pure fermionic Gaussian state implies that nonfaithfulness is equivalent to a nonzero linear annihilator of the global ground state supported in the patch~\cite{Bravyi}. Translate the interval to $0,\ldots,R-1$, and encode its $a$- and $b$-coefficient sequences as positive-power polynomials $\alpha(z),\eta(z)$ of degree at most $R-1$. These evaluate the coefficient Fourier transform at $-k$ when $z=e^{\ii k}$. The ground-state polar symbol gives the annihilator condition
\begin{equation}\label{eq:annihilator}
 \alpha(z)=\ii\frac{v+w/z}{E(z)}\eta(z),\qquad z^N=1.
\end{equation}
Here $E(z)>0$ is the energy in~\eqref{eq:energy} on the physical roots. Squaring and clearing the denominator yields
\begin{equation}\label{eq:Qpolynomial}
 Q(z):=z(v+wz)\alpha(z)^2+(vz+w)\eta(z)^2=0,\qquad z^N=1,
\end{equation}
Thus $Q$ vanishes at all $N$th roots of unity. The degree of $Q$ is at most $2R<N$, so $Q$ is the zero polynomial. If both coefficient polynomials are nonzero, the orders at $z=0$ of its two summands are respectively $1+2\operatorname{ord}_0\alpha$ and $2\operatorname{ord}_0\eta$, because $v,w\ne0$. An odd order cannot cancel an even order. If either polynomial is zero, the identity forces the other to be zero. This contradicts a nonzero annihilator.
\end{proof}

For odd $N$, take $R=(N-1)/2$. All intervals of this length have the same faithful reduction by translation invariance, and shorter supports embed in one of them. Proposition~\ref{prop:flux} excludes every such jump for sufficiently large $\beta$. Hence $\Rst\geq(N+1)/2$, which matches Proposition~\ref{prop:upper}. For even $N$, use $R=N/2-1$ to obtain $\Rst\geq N/2$. This proves the low-temperature parts of Theorem~\ref{thm:main}.

The strict inequality $2R<N$ is essential to the polynomial argument. At equality, the polynomial can be a nonzero multiple of $z^N-1$. Appendix~\ref{app:alias} gives an exact four-site example with a nonfaithful two-site ground-state reduction. That example does not construct a finite-temperature stationary bath at half-ring support.

\subsection{Explicit rational certificates}\label{sec:certificates}
At $(v,w)=(3,4)$, the gap is at least one. Rational interval bounds on the ground-state polar matrix prove the local faithfulness margins in Table~\ref{tab:cert}. Combining them with Proposition~\ref{prop:flux} and the all-temperature upper construction gives exact support values on the stated closed inverse-temperature intervals.

\begin{table}[t]
\caption{Exact low-temperature certificates for $(v,w)=(3,4)$. The excluded patch has size $R_0$; the $\Rst$ column gives the exact minimum for every finite $\beta\geq\beta_0$. The thresholds are sufficient, not optimized.}\label{tab:cert}
\centering\small
\begin{tabular}{@{}rrrrl@{}}\toprule
$N$ & $R_0$ & $\beta_0$ & $\Rst$ & Certified $m_S$ lower bound\\\midrule
5 & 2 & 16 & 3 & $1/(4\cdot10^6)$\\
6 & 3 & 24 & 4 & $1/(8\cdot10^9)$\\
7 & 3 & 31 & 4 & $1/(8\cdot10^{12})$\\
9 & 4 & 59 & 5 & $1/(16\cdot10^{24})$\\\bottomrule
\end{tabular}
\end{table}

The certificates use exact rational arithmetic, not rounded numerical ranks. They bound a local singular value by $1-\delta$, giving $m_S\geq(\delta/2)^{R_0}$, and verify $e^{-\beta_0}<m_S$ by a finite positive Taylor sum for $e^{\beta_0}$. Appendix~\ref{app:cert} records the protocol and files. Floating-point and high-precision full-Fock controls are supplied separately as diagnostic checks; they are not the proofs of these interval-wide conclusions.

%% file: sections/05_high_temperature.tex
\section{The sharp high-temperature threshold}\label{sec:high}
We now prove the lower half of~\eqref{eq:allbounds} and the matching high-temperature construction. The first step explains why allowing nonlinear jumps does not lower this particular stationary-state support minimum.

\subsection{A state-specific positive Gaussian realization}
Write the two-point matrix $G$ and the real antisymmetric covariance $\Gamma$ as
\begin{equation}\label{eq:covariance}
 G_{rs}=\Tr(\rho\gamma_r\gamma_s)=\delta_{rs}-\ii\Gamma_{rs},
 \qquad \Gamma^T=-\Gamma\in\mathbb R^{2N\times2N}.
\end{equation}
\begin{proposition}[Positive same-patch realization]\label{prop:realization}
Let $\rho$ be a faithful even Gaussian state and fix a finite collection of allowed CAR patches. Any jump on one patch has, at $\rho$, the same derivatives of all quadratic observables as a finite family of linear jumps and a quadratic Hamiltonian on that same patch. A nonscalar original jump yields nonzero positive noise. Any Hermitian coherent term has a quadratic representative for these derivatives.

Consequently, a nontrivial generator with jumps on the allowed patches and an unrestricted Hamiltonian leaves $\rho$ stationary if and only if such a generator exists with linear jumps and a quadratic Hamiltonian. The replacement need not preserve the number of jumps.
\end{proposition}

Here is the positive matrix behind the realization. For a parity-homogeneous $L$ of parity $\pi_L\in\{1,-1\}$, set
\begin{align}
 F_r&=\gamma_rL-\pi_L L\gamma_r,\nonumber\\
 A_r&=\pi_L L^\adj\gamma_rL-\tfrac12\{L^\adj L,\gamma_r\},\label{eq:graded}\\
 M_{rs}&=\langle F_r^\adj F_s\rangle_\rho,\qquad
 X_{ra}=\tfrac12\langle\{\gamma_a,A_r\}\rangle_\rho.\nonumber
\end{align}
Then $M\succeq0$, $X$ is real, and both are supported on the same patch. Wick contraction gives
\begin{align}\label{eq:gaussian_tangent}
 \dot G&=XG+GX^T+M\nonumber\\
       &=[C,G]-\tfrac12\{\Rea M,G\}+M,
\end{align}
where $C=(X-X^T)/2$ and $X+X^T=-\Rea M$. Here $\Rea M$ means the entrywise real part of the \emph{real-space} noise matrix; its Fourier symbol is not generally the entrywise real part of $M(k)$. Factorizing $M$ produces the local linear jumps. Appendix~\ref{app:reduction} proves the proposition, including mixed parity, the coherent representative, and nontriviality.

This construction uses the familiar Gaussian tangent-space description~\cite{KrausOsborne,Bravyi}, while retaining support and complete-positivity data needed here. It does \emph{not} identify the full derivative of the original nonlinear dynamics. Rather, if the original full state is stationary, its quadratic derivatives vanish; the constructed quasi-free evolution preserves Gaussianity~\cite{BarthelZhang}, so vanishing covariance derivative makes that same Gaussian density operator stationary. Conversely, linear jumps are already admissible nonlinear jumps. This is an equivalence of \emph{existence} under the free-$H_c$ convention of Section~\ref{sec:model}.

\subsection{A finite-grid obstruction at every temperature}
Suppose a stationary family exists with jump support at most $R$, and put $D=R-1$. Apply the realization and average its translates around the ring. Translation averaging is a proof step, not an assumption that the original bath was homogeneous. Positivity preserves nontriviality. To see what support imposes, encode a translated patch jump by the two-component coefficient polynomial $f_\alpha(k)=\sum_{j=0}^{R-1}\ell_{\alpha j}e^{\ii kj}$. Absorbing the averaging normalization into these coefficients gives
\begin{equation}\label{eq:noisegram}
 M(k)=4\sum_\alpha\overline{f_\alpha(k)}f_\alpha(k)^T\succeq0.
\end{equation}
Thus $M(k)$ is a matrix Laurent polynomial of degree at most $D$, positive on the \emph{whole circle}, not only on the physical grid. Write
\begin{equation}
 M^\sharp(k)=M(-k)^T,\quad B=\tfrac12(M+M^\sharp),\quad S=\tfrac12(M-M^\sharp).
\end{equation}
Here $B\succeq0$ is precisely the Fourier symbol of $\Rea M$ in~\eqref{eq:gaussian_tangent}. The operation $\sharp$ records complex conjugation in real space; $h^\sharp=-h$. The thermal two-point matrix is
\begin{equation}\label{eq:thermalG}
 G(k)=\Id+\tau(k)h(k)/E(k),\qquad \tau(k)=\tanh(\beta E(k)/2).
\end{equation}
The diagonal entries of the stationary equation~\eqref{eq:gaussian_tangent} in the two energy bands give
\begin{equation}\label{eq:band}
 S_{++}=\tau B_{++},\qquad S_{--}=-\tau B_{--}.
\end{equation}
Define the real even trigonometric polynomials
\begin{equation}\label{eq:ab}
 a(k)=\tfrac12\Tr B(k)\geq0,\qquad b(k)=\tfrac12\Tr(h(k)S(k)).
\end{equation}
The identities $B^\sharp=B$ and $S^\sharp=-S$, together with $h^\sharp=-h$, make $a$ and $b$ even. Their Laurent degrees are at most $D$ and $D+1$, respectively, so they are polynomials of those degrees in $x=\cos k$. In the band basis,
\[
 b=\tfrac E2(S_{++}-S_{--})
   =\tfrac{E\tau}{2}(B_{++}+B_{--})=E\tau a.
\]
Hence
\begin{equation}\label{eq:scalarthermal}
 b(x)=a(x)E(x)\tanh(\beta E(x)/2)
\end{equation}
on the finite Fourier grid. No division by $a$, a damping matrix, or a possibly dark mode has been used.

Set $x(y)=(y^2-v^2-w^2)/(2vw)$ and
\begin{equation}\label{eq:pq}
 p(y)=ya(x(y))-b(x(y)),\quad q(y)=ya(x(y))+b(x(y)).
\end{equation}
Both polynomials have degree at most $2R$. Equation~\eqref{eq:scalarthermal} implies
\begin{equation}\label{eq:expzero}
 p(y)-e^{-\beta y}q(y)=0
\end{equation}
at $y=\pm E(k)$ for each distinct cosine node: there are $2(\lfloor N/2\rfloor+1)$ distinct real zeros. Indeed, $vw\ne0$ makes $E^2$ injective on the cosine nodes, and the gap separates the positive and negative energies. The negative-energy equations are algebraically implied by the positive ones, but are distinct zeros of the \emph{same} function~\eqref{eq:expzero}.

A nonzero function $p-e^{-\beta y}q$ with polynomial degrees at most $m$ has at most $2m+1$ distinct real zeros. Multiply by $e^{\beta y}$, differentiate $m+1$ times, and apply Rolle's theorem. The result is $e^{\beta y}(\partial_y+\beta)^{m+1}p$, whose polynomial factor has degree at most $m$; the operator on polynomials is injective for $\beta\ne0$. The case $p=0$ is immediate. Identical vanishing forces both polynomials to vanish.

If $N\geq4R$, the number of signed nodes is at least $4R+2$. Hence $p=q=0$, so $a=b=0$. Positivity forces $B=0$ and then $M=0$, contradicting the nonscalar original jump. Thus every finite positive temperature obeys
\begin{equation}
 \Rst\geq\lfloor N/4\rfloor+1.
\end{equation}

\subsection{Positive interpolation attains the bound}
Take $D=\lfloor N/4\rfloor\geq1$. There are at most $2D+2$ distinct energy-squared nodes. Appendix~\ref{app:interpolation} constructs, for all sufficiently small positive $\beta$, real polynomials of degrees $D,D+1$ satisfying~\eqref{eq:scalarthermal} and
\begin{equation}\label{eq:nearidentity}
 a_\beta=1+O(\beta^2),\qquad b_\beta=O(\beta)
\end{equation}
coefficientwise. This is a finite-node Pad\'e interpolation argument using the positive partial-fraction expansion of $\sqrt z\tanh(\sqrt z/2)$, not a new general interpolation theory.

The scalar solution must be lifted without increasing the jump support. Put $x_0=-v/w$; then $x_0\ne\pm1$. Define
\begin{align}\label{eq:lift}
 r&=\frac{b(x_0)}{w(1-x_0^2)},\qquad
 \nu(x)=\frac{b(x)-wr(1-x^2)}{v+wx},\nonumber\\
 S(k)&=r\sin k\,\sigma_x+\nu(\cos k)\sigma_y,\nonumber\\
 M(k)&=a(\cos k)\Id+S(k).
\end{align}
The numerator defining $\nu$ vanishes at $x_0$, so $\deg\nu\leq D$. We have $\Tr(hS)/2=b$ and $M(k)\to\Id$ uniformly on the entire circle. Therefore $M$ is strictly positive there for sufficiently small $\beta$.

At each physical Fourier node set
\begin{equation}\label{eq:Ccorr}
 C_c(k)=\frac{[h(k),S(k)]}{4E(k)\tau(k)}.
\end{equation}
It is anti-Hermitian with the reality symmetry of a real-space antisymmetric Majorana matrix. Equation~\eqref{eq:scalarthermal} makes $S-a\tau h/E$ perpendicular to $h$ in the Pauli-vector representation. Consequently
\begin{equation}
 [C_c,G]-aG+M=0.
\end{equation}
The inverse discrete Fourier transform of $C_c$ defines an admissible quadratic correction, generally of global support.

Finally, a positive block Gram factorization of $M$ supplies actual jump coefficients on $D+1$ consecutive sites. Appendix~\ref{app:factor} gives a direct near-identity construction. Matrix Fej\'er--Riesz factorization is the standard broader framework~\cite{DritschelRovnyak}; positivity on only the finite sample grid would not suffice for this step. The constructed quasi-free generator preserves Gaussianity, so the covariance equation is a full-state stationary equation. This proves~\eqref{eq:highlaw} and completes Theorem~\ref{thm:main}.

An exact rational example at $N=4$, $(v,w)=(3,4)$, $\beta=\log(101/100)$ is included in the companion archive. It verifies a positive local Gram matrix and the full $16$-dimensional density-matrix equation. Removing the correction from that particular construction fails; it does not follow that every other bath without a correction fails at those parameters.

%% file: sections/06_discussion_verification.tex
\section{Discussion}\label{sec:discussion}
The quarter- and half-ring scales arise from different obstructions. At high temperature, the same-patch realization transfers the full nonlinear jump class to a positive finite-degree noise symbol. Too many signed energy nodes exclude supports at or below one quarter of the ring; near-identity interpolation attains the next integer. At low temperature, each short nonscalar jump loses ground-state population with the same sign. The strict sub-half faithfulness lemma and the more-than-half thermal-reversal construction then meet at odd size.

The unresolved even-size boundary is substantive. At $2R=N$, the polynomial in Lemma~\ref{lem:faithful} can be a nonzero multiple of $z^N-1$. Appendix~\ref{app:alias} supplies an exact four-site example with a nonfaithful half-ring reduction. This is a failure of that faithfulness conclusion, not evidence of finite-temperature attainability at half support. The six-site certificate resolves one even instance only. The intermediate-temperature minima, monotonicity in $\beta$, optimal sufficient thresholds, and their size dependence remain undetermined.

Several nearby tasks impose different resources. Johnson, Ticozzi, and Viola characterize frustration-free quasi-local stabilization of mixed states, including full-rank targets~\cite{JohnsonTicozziViola}; their target is an attractive fixed point of neighborhood generators. In that literature ``quasi-local'' can mean exact specified neighborhoods, rather than decaying tails. Carlen, Huse, and Lebowitz exclude interacting Gibbs stationary states under an ergodic boundary-subsystem dissipator, with the dissipative and Lamb-shift action localized there~\cite{CarlenHuseLebowitz}. Those hypotheses differ from an arbitrary global $H_c$ and a potentially nonrelaxing jump family. Tang, Barad, and Wen study locality for dissipative ground-state preparation with linear jumps~\cite{TangBaradWen}; their preparation problem does not supply the faithful finite-temperature minima proved here.

The present bounds should therefore be read as exact finite-volume feasibility results. An arbitrarily small but nonzero noise strength is allowed; approximate stationarity or a bound on the coherent correction would be different problems. The $\beta=0$ endpoint and excluded product, flat-band, and gap-closing parameters need not follow by continuity of an integer support minimum. Fixing the Hamiltonian, charging the support of coherent terms, or demanding attraction would also change the optimization. The retained deferred-findings note separates those branches rather than merging their conclusions into this support law.

\subsection*{Evidence and availability}\label{sec:verification}
The paired-ring results and Proposition~\ref{prop:realization} have analytic proofs in this article. The rational certificates verify specified finite instances; numerical controls are diagnostics. Neither is a Lean formalization of the paired-ring theorem. The supplied Lean acceptance concerns a \emph{separate number-conserving global-KMS obstruction}, stated and proved in the companion supplement with its exact coverage and limitations~\cite{Lean,Mathlib}. No new Lean compilation is claimed for this revision.

The accompanying package contains editable sources, figure generators, the claim-to-evidence map, calculation sources and certificates, and a source/version index. A fresh scoped replay reproduced the four rational certificates byte-for-byte and passed the nine exact four-site checks, together with selected analytic and Gaussian-reduction controls; the receipt identifies the tested scope. The formal archive retains the accepted sources, cold-build logs, and historical dependency hashes. A portable Lean rebuild and public deposit remain pending.

\subsection*{Research contributions and acknowledgments}\label{sec:contributions}
Mark Gladden directed the AbPh research and manuscript project through EQP AI, an independent research laboratory. AI systems contributed substantively to mathematical exploration, derivations, proof drafts, computational tests, internal criticism, formalization, literature comparison, and writing. Separate-context and blinded internal assessments, including the present AI scientific review, are not external human peer review. The author remains responsible for approving the claims, references, disclosure, and submission. This revision preserves the stated support results; separately reported scientific observations are not incorporated as additional theorems.

The author acknowledges the researchers cited where their results and methods enter. Citation implies neither participation nor endorsement. No measured research-time or compute-total claim is made.

\paragraph{Lean coverage update (24 December 2026).} A later local Lean verification for this article's version 0.4 checks Theorem 1(1)--(3) and Proposition 3, including the finite- and high-temperature support results, the odd and even low-temperature results, and the same-patch reduction. The checked formal package selects these results separately from the finite certificates and companion supplement. The written proofs are preserved. This coverage note reports local checks.

%% file: sections/appendices.tex
\section{Positive same-patch realization of quadratic derivatives}\label{app:reduction}
\setcounter{equation}{0}
This appendix supplies the realization used in Section~\ref{sec:high}. It applies to an arbitrary even Gaussian state for the tangent identities. Faithfulness is needed only to preserve nontriviality in the stationary-existence implication.

\subsection{Graded locality and the product identity}
Let $L$ be parity homogeneous, with parity $\pi_L=1$ for even and $\pi_L=-1$ for odd, and define $F_r,A_r$ by~\eqref{eq:graded}. The useful alternative formula is
\begin{equation}\label{eq:Aalternative}
 A_r=\tfrac12[L^\adj L,\gamma_r]+\pi_L L^\adj F_r.
\end{equation}
For $r$ outside the support of $L$, graded locality gives $F_r=A_r=0$. For $r$ inside, $A_r$ is an odd Hermitian patch operator. For odd $L$, $A_r$ is \emph{not} the ordinary Heisenberg derivative of $\gamma_r$; it is an auxiliary operator for even products. Direct expansion gives the exact operator identity
\begin{equation}\label{eq:productidentity}
 \cD_L^*(\gamma_r\gamma_s)=A_r\gamma_s+\gamma_rA_s+F_r^\adj F_s.
\end{equation}
It also holds when $r=s$.

For an odd operator $A$ and an even Gaussian state, Wick contraction gives
\begin{equation}\label{eq:wickidentity}
 \langle A\gamma_s\rangle
   =\frac12\sum_a\langle\{\gamma_a,A\}\rangle G_{as},
 \qquad
 \langle\gamma_rA\rangle
   =\frac12\sum_aG_{ra}\langle\{\gamma_a,A\}\rangle.
\end{equation}
To see the signs explicitly, expand $A$ in distinct odd Majorana monomials. The anticommutator with $\gamma_a$ removes an occurrence at position $b$ with coefficient $2(-1)^{b-1}$. Pairing the external Majorana with that position in Wick's formula has the same sign, since the monomial length is odd. The remaining contractions agree. CAR reduction handles repeated indices before this expansion. No inverse covariance or purity limit is used.

With $M,X$ as in~\eqref{eq:graded}, $M\succeq0$ follows from
\begin{equation}
 z^\adj Mz=\left\langle\left(\sum_rz_rF_r\right)^\adj
                          \left(\sum_sz_sF_s\right)\right\rangle\geq0.
\end{equation}
Hermiticity of the anticommutators makes $X$ real. Its rows outside the patch vanish, and its columns outside vanish because an external Majorana anticommutes with each odd local $A_r$. Taking expectations in~\eqref{eq:productidentity} and using~\eqref{eq:wickidentity} yields
\begin{equation}\label{eq:tangentdetail}
 \dot G=XG+GX^T+M.
\end{equation}
Applying the product identity to the CAR anticommutator gives $X+X^T=-\Rea M$. Equivalently, with $C=(X-X^T)/2$,
\begin{equation}\label{eq:GammaTangent}
 \dot\Gamma=[C,\Gamma]-\tfrac12\{\Rea M,\Gamma\}-\Ima M.
\end{equation}

\subsection{Complete positivity, parity, and nontriviality}
Factor the patch-supported matrix as
\begin{equation}\label{eq:localfactor}
 M_{rs}=4\sum_\alpha\overline{\ell_{\alpha r}}\ell_{\alpha s},\qquad
 J_\alpha=\sum_{r\in S}\ell_{\alpha r}\gamma_r,\qquad
 K_L=\frac{\ii}{4}\wvec^TC\wvec.
\end{equation}
There are at most $2|S|$ jumps for each homogeneous-parity component. For a linear $J_\alpha$, its graded derivative is $2\ell_{\alpha r}\Id$; its drift is $-\Rea M/2$ without an antisymmetric part. The quadratic Hamiltonian supplies $[C,G]$. Thus the generator in~\eqref{eq:localfactor} is a genuine completely positive full-Fock generator with exactly the same quadratic derivatives at the chosen state as $\cD_L$.

For $L=L_{\rm even}+L_{\rm odd}$, the cross terms have odd parity when tested against even quadratic observables. Their expectations vanish in an even state, so the two parity components may be realized separately. This does not enlarge the patch. For an arbitrary Hermitian $K$, only its even part contributes to these derivatives. Put
\begin{equation}
 A_r^K=\ii[K_{\rm even},\gamma_r],\qquad
 Y_{ra}=\tfrac12\langle\{\gamma_a,A_r^K\}\rangle.
\end{equation}
Then $Y$ is real antisymmetric and the quadratic Hamiltonian $(\ii/4)\wvec^TY\wvec$ gives the same covariance derivative. A local term of $K$ has a replacement on the same patch; an unrestricted term need not be local.

If the state is faithful and $\Tr M=0$, positivity implies $F_r=0$ for every $r$. Expand $L$ in distinct Majorana monomials: a graded derivative at an index in a nonempty monomial isolates its coefficient in a linearly independent monomial of one lower degree. Hence $L$ is scalar if even and zero if odd. A nonscalar original jump therefore gives nonzero $M$, and positive noise matrices cannot cancel on summation.

For a stationary original full state, all constructed covariance derivatives vanish. Quasi-free evolution with linear jumps and a quadratic Hamiltonian preserves even Gaussian states~\cite{BarthelZhang}; the covariance equation is autonomous, and a Gaussian state is determined by its covariance~\cite{Bravyi}. The constructed state is consequently stationary on the full algebra. The converse is inclusion of the linear class in the allowed class. These statements do not equate nonlinear and Gaussian dynamics away from this state, nor their fourth- and higher-order derivatives. At a nonfaithful Gaussian state, the identities remain valid but the nontriviality implication can fail.

\section{Finite-node interpolation and a local positive factor}\label{app:interpolation}
\setcounter{equation}{0}
Fix $D\geq1$ and at most $2D+2$ distinct positive values $z_j=E(x_j)^2$. Complete them, if necessary, to exactly $2D+2$ distinct positive values in the same nondegenerate energy-squared interval. Consider the function analytic near zero
\begin{equation}\label{eq:partialfraction}
 F(z)=\sqrt z\tanh(\sqrt z/2)
     =4z\sum_{m\geq0}\frac{1}{\pi^2(2m+1)^2+z}.
\end{equation}
The apparent square-root ambiguity is removable. The series follows by logarithmically differentiating the standard product for $\cosh$~\cite[Eq.~4.36.2]{DLMF}.

Put $\varepsilon=\beta^2$ and seek an interpolant $p_\varepsilon/q_\varepsilon$ of numerator and denominator degrees at most $D+1,D$, normalized by $q_\varepsilon(0)=1$, to $F$ at $\varepsilon z_j$. Index the $2D+2$ nodes as $t_j=\varepsilon z_j$, $j=0,\ldots,2D+1$. For $\varepsilon\ne0$, the interpolation equations are equivalently
\begin{equation}\label{eq:divdiff}
 [t_0,\ldots,t_r]\bigl(q_\varepsilon F-p_\varepsilon\bigr)=0,
 \qquad r=0,\ldots,2D+1,
\end{equation}
where brackets denote divided differences. This is a linear system in the polynomial coefficients. For an analytic function, the divided differences extend analytically to coincident nodes, where they become Taylor coefficients. Thus the limiting equations require the coefficients through order $2D+1$ of $q_0F-p_0$ to vanish: precisely the type-$(D+1,D)$ Pad\'e system. Its first $D+2$ equations determine the numerator; the remaining $D$ equations for the denominator have coefficients
\begin{equation}
 F_{r-j},\qquad r=D+2,\ldots,2D+1,\qquad j=1,\ldots,D.
\end{equation}
For $r\geq1$, write
\begin{equation}
 F_r=4(-1)^{r-1}\mu_r,\qquad
 \mu_r=\sum_{m\geq0}[\pi^2(2m+1)^2]^{-r}.
\end{equation}
After reversing columns and changing row and column signs, the denominator matrix is a nonzero scalar multiple of $(\mu_{i+j})_{i,j=1}^D$. It is positive definite: for real $c\ne0$,
\begin{equation}\label{eq:Hankel}
 \sum_{i,j=1}^Dc_ic_j\mu_{i+j}
 =\sum_{m\geq0}\left(\sum_{i=1}^Dc_i[\pi^2(2m+1)^2]^{-i}\right)^2>0.
\end{equation}
A nonzero polynomial cannot vanish on the infinite distinct positive set inside this sum. Thus the limiting system is invertible, and its coefficients and solution vary analytically with $\varepsilon$ near zero.

Since $p_0(0)=F(0)=0$, one has $p_\varepsilon(0)=O(\varepsilon)$. Set
\begin{equation}\label{eq:abconstruction}
 a_\beta(x)=q_\varepsilon(\varepsilon E(x)^2),\qquad
 b_\beta(x)=\beta^{-1}p_\varepsilon(\varepsilon E(x)^2).
\end{equation}
The affine dependence of $E^2$ on $x$ gives degrees at most $D,D+1$. Coefficientwise, $a_\beta=1+O(\beta^2)$ and $b_\beta=O(\beta)$. At the specified nodes, $b_\beta/a_\beta=E\tanh(\beta E/2)$. The denominator is nonzero there for small $\beta$, since it tends to one. This is the interpolation assertion used in Section~\ref{sec:high}; the positive moment argument is a standard Pad\'e mechanism, used here with the finite support budget kept explicit.

\subsection{From a positive symbol to patch jumps}\label{app:factor}
For the lifted symbol~\eqref{eq:lift}, write
\begin{equation}
 M(k)=M_0+\sum_{d=1}^D(M_de^{\ii dk}+M_d^\adj e^{-\ii dk}).
\end{equation}
Define a $2(D+1)\times2(D+1)$ Hermitian block matrix $\mathcal Q$, indexed by $0,\ldots,D$, by
\begin{equation}\label{eq:blockGram}
 \mathcal Q_{jj}=\frac{M_0}{D+1},\qquad
 \mathcal Q_{0d}=M_d,\qquad \mathcal Q_{d0}=M_d^\adj\ (d\geq1),
\end{equation}
with all other off-diagonal blocks zero. For $V(k)=(\Id,e^{\ii k}\Id,\ldots,e^{\ii Dk}\Id)^T$,
\begin{equation}
 V(k)^\adj\mathcal QV(k)=M(k).
\end{equation}
As $\beta\to0$, $\mathcal Q\to\Id_{2(D+1)}/(D+1)$, so $\mathcal Q\succ0$ for sufficiently small $\beta$. Use the upper-triangular Cholesky factor $T$ with $\mathcal Q=T^\adj T$. The rows of $TV(k)$ are polynomials of degree at most $D$. Their coefficients, divided by two in the normalization~\eqref{eq:localfactor}, are linear jumps on $D+1$ sites. Translating these patch jumps around the ring gives the required Fourier noise symbol. This direct factorization is sufficient near the identity; the general matrix Fej\'er--Riesz theorem~\cite[Theorem~2.1]{DritschelRovnyak} provides the broader context. The construction proves existence on a fixed-size temperature interval, not a numerically uniform threshold in $N$.

\section{A half-ring ground-state alias}\label{app:alias}
\setcounter{equation}{0}
The strict support hypothesis of Lemma~\ref{lem:faithful} cannot be replaced by $2R\leq N$ using the same conclusion. For $N=4$, $v=3$, $w=4$, order all $a$ coordinates before all $b$ coordinates. The ground-state correlation matrix is
\begin{equation}\label{eq:aliasG}
 G_0=\begin{pmatrix}\Id&-\ii U\\ \ii U^T&\Id\end{pmatrix},\qquad
 U=\frac1{10}\begin{pmatrix}
 3&9&-3&1\\1&3&9&-3\\-3&1&3&9\\9&-3&1&3
 \end{pmatrix}.
\end{equation}
The matrix $U$ is orthogonal and
\begin{equation}
 G_0\ell=0,\qquad \ell=(3\ii,\ii,0,0;1,3,0,0)^T.
\end{equation}
Thus $\ell^T\wvec$ is a ground-state annihilator supported on two adjacent sites, and the two-site reduced density matrix is not faithful. Its coefficient polynomials satisfy
\begin{equation}
 \alpha(z)=\ii(3+z),\qquad\eta(z)=1+3z,\qquad
 z(3+4z)\alpha(z)^2+(3z+4)\eta(z)^2=4(1-z^4).
\end{equation}
The last polynomial vanishes at the four physical Fourier points without vanishing identically. This is an exact finite-grid control on the strictness of the faithfulness lemma, not a finite-temperature attainability result.

\section{Rational ground-bound certificates}\label{app:cert}
\setcounter{equation}{0}
For $(v,w)=(3,4)$, write the ground correlation matrix in the form of~\eqref{eq:aliasG} with the appropriate $N\times N$ polar matrix $U$. Its site-block symbol is $U(k)=(v+we^{\ii k})/E(k)$. Acting on a coefficient polynomial in $z=e^{\ii k}$ as in~\eqref{eq:annihilator} uses $U(-k)=(v+w/z)/E(k)$. Let $U_S$ be the submatrix on an $R_0$-site interval. The local Majorana correlation matrix has eigenvalues $1\pm s_j(U_S)$. By Gaussian canonical form, the smallest local density eigenvalue is
\begin{equation}\label{eq:localmin}
 m_S=\prod_{j=1}^{R_0}\frac{1-s_j(U_S)}2.
\end{equation}

The supplied rational computation encloses each Fourier coefficient using a rational enclosure of $\pi$, Taylor remainders for sine and cosine, and integer-based enclosures of the inverse square root. The $\pi$ enclosure is obtained by the Machin arctangent identity and alternating-series remainders. The trigonometric enclosures use 80 recurrence steps with explicit rational remainder bounds. Let $U_c$ be the rational midpoint matrix and let $\epsilon$ be a rational upper bound on $\norm{U_S-U_c}_2$. Exact $LDL^T$ elimination, with every pivot positive, verifies
\begin{equation}\label{eq:ldl}
 (1-\delta-\epsilon)^2\Id-U_c^TU_c\succ0,
 \qquad 1-\delta-\epsilon>0.
\end{equation}
It follows that $s_{\max}(U_S)<1-\delta$, and hence $m_S\geq(\delta/2)^{R_0}$. The values of $\delta$ are respectively $10^{-3},10^{-3},10^{-4},10^{-6}$ for the four rows of Table~\ref{tab:cert}.

The gap lower bound is one. A finite sum of positive terms verifies
\begin{equation}\label{eq:expcert}
 \sum_{j=0}^{J-1}\frac{\beta_0^j}{j!}>\frac{1}{(\delta/2)^{R_0}},\qquad J=\max(120,3\beta_0).
\end{equation}
Consequently $e^{-\beta}\leq e^{-\beta_0}<(\delta/2)^{R_0}\leq m_S$ for every $\beta\geq\beta_0$. Since $M_S\leq1$, the strict inequality required by Proposition~\ref{prop:flux} holds, including the stated endpoints. Larger supported intervals are not excluded by this calculation.

The four \texttt{ground\_bound\_N*.json} files ($N=5,6,7,9$) record every enclosure, rational pivot, density bound, and exponential comparison. They are supplied under \path{reproducibility/calculations/DRE10/certificates/}. The generator is \path{reproducibility/calculations/DRE10/calculations/rational_ground_bounds.py}. Replaying that script reproduces the files byte-for-byte. Exactness refers to the arithmetic and the stated enclosure proof; it is not a Lean certificate for the paired-ring theorem.

The certificate-margin plot is retained in the companion supplement. It visualizes the arithmetic slack in the exponential comparison, not a physical transition temperature.